\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,hyperref}
\hypersetup{hidelinks,
  pdftitle={Finding Two Connected Factors of a Finite Dynamical System in Quasipolynomial Time},
  pdfauthor={Nuutti Kuosa}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{auxlemma}{Lemma}

\newtheorem*{corollary}{Corollary}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\mass}{\operatorname{mass}}
\title{Finding Two Connected Factors of a Finite Dynamical System in Quasipolynomial Time}
\author{Nuutti Kuosa}
\date{22 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Doré, Perrot, Porreca, Riva and Rolland asked whether their tree methods
could be used to find two nontrivial connected factors of a given finite
dynamical system. We give a deterministic algorithm for this problem.
Given the successor table of an \(N\)-state system \(B\), the algorithm
constructs connected systems \(X\) and \(Y\), each with at least two
states, such that \(X\times Y\cong B\), or determines that no such pair
exists. Its bit complexity is \(\exp(O((\log(2N))^3\log\log(4N)))\),
even when \(B\) is disconnected. All ordered pairs of factor isomorphism
types can be listed within the same total bound. The proof uses two
predecessor paths to control branching across tree levels and bounds the
arithmetic search at each level. Whether one factorization can be found
in polynomial time remains open.
\end{abstract}

\section{Problem and result}
Doré et al.\ give a polynomial-time algorithm for division by a specified
finite dynamical system when the quotient is connected
\cite[Algorithm~3.12 and Theorem~3.13]{dore}. They close their
paper by asking whether their tree methods can find a nontrivial solution
of \(X\times Y\cong B\) when both \(X\) and \(Y\) are unknown and
connected \cite[Sec.~6, p.~14]{dore}.
Trying all connected systems on at most \(\sqrt{N}\) states as the smaller
factor already gives a \(2^{O(\sqrt N)}\operatorname{poly}(N)\)-time
search on an \(N\)-state input, as shown below. To obtain a quasipolynomial
bound, we search for both factors along two predecessor paths in \(B\).
Mahler measure and residues of differential forms control the number of
arithmetic trials required at each extension.

Write \(B=(V,f)\), where \(f:V\to V\) is given explicitly and
\(N=|V|\ge1\). The synchronous product advances both coordinates by one
step. Connectedness refers to the underlying undirected graph.

\begin{theorem}\label{main}
Given \(B\), one can deterministically construct successor tables of
connected \(X,Y\) with \(|X|,|Y|\ge2\) and \(X\times Y\cong B\), or
decide that no such pair exists, in
\[
          \exp\!\bigl(O((\log(2N))^3\log\log(4N))\bigr)
\]
bit operations. All ordered pairs of isomorphism types can be listed
within the same total time.
\end{theorem}
\begin{corollary}[Reducibility of a connected target]
For every explicit connected \(B\), the same bound decides whether \(B\)
is a product of two systems of at least two states, and constructs a
pair whenever one exists. For \(B\) a dendron, both factors are dendrons.
\end{corollary}
\begin{proof}
The coordinate projections of a nonempty product are surjective graph
homomorphisms. Each sends a weakly connected graph onto a weakly
connected graph, so connectedness of the target forces connectedness
of both factors \cite[pp.~39, 185]{rolland}. Theorem~\ref{main} now
applies to every nontrivial factorisation. If every product state
eventually reaches the same fixed pair, projecting the orbit of any
pair shows that each coordinate reaches the corresponding fixed point.
\end{proof}

\paragraph{Comparison with known division.}
To derive the elementary search bound, take a smaller factor on
\(m\le\sqrt N\) states. Delete its cycle edges, order the
resulting rooted trees in cycle order, and choose an order on the
children of every vertex. This plane forest has a balanced-parenthesis
encoding of length \(2m\), with one opening and one closing parenthesis
per vertex. Conversely, the roots of each nonempty decoded forest
can be linked in cyclic order. Try all words for \(2\le m\le\sqrt N\)
with \(m\mid N\), discard invalid words, and use the connected-quotient
algorithm on each decoded factor. There are at most \(4^m\) words at
size \(m\), and \(N/m\ge2\) for these trials. Theorem~\ref{main}
improves this elementary consequence of known division to a
quasipolynomial bound and also bounds the total time to list all pairs.

\paragraph{Related work.}
Dennunzio et al.\ formulated decomposition questions in the semiring of
finite dynamical systems \cite{ddfmp}. Unrolling was developed in work
on transient trees and division by a specified system
\cite{dfpr,ng,dore}. Naquin and Gadouleau give a polynomial division
algorithm for dendrons and prove unique factorisation in certain
submonoids; their Figure~7 exhibits nonunique factorisation for
dendrons in general \cite[Theorems~39 and~56]{ng}.
For permutations, Bridoux et al.\ study division and give an
\(\exp(O(\sqrt N))\) test for unrestricted irreducibility of sums of
cycles \cite[author version, Sec.~6, p.~19 and Appendix~C, Prop.~3, p.~22]{bcpr}. With connected
factors a permutation target forces both factors to be single cycles,
so their lengths can be tried directly. Crespelle, Phan and Richard
study division and polynomial equations on the cycle part using
the greatest-common-divisor and least-common-multiple rule for cycle
products \cite{cpr}.
Porreca and Rolland obtain polynomial algorithms for injective and
pseudo-injective univariate equations and identify the complexity of
general reducibility as open \cite[Sec.~7]{pr}. Ascone, Porreca and
Rolland prove NP-hardness for linear equations with a constant side and
three variables \cite{apr}; their reduction concerns a different
family of equations from the single product studied here.

For undirected graphs, Imrich gives a polynomial factorisation algorithm
for connected nonbipartite graphs \cite{imrich}, and Calderoni et al.\
reduce graph isomorphism to direct-product compositeness for general
undirected graphs \cite{cmm}. The directed polynomial algorithm of
Imrich and Klöckl uses stronger connectivity conditions and thinness
conditions on successive quotients
\cite[Theorem~3.6 and Corollary~3.7, p.~473]{ik}. For instance, distinct
vertices of a directed cycle have neither a common successor nor a
common predecessor, although the cycle is connected as a dynamical
system. Among the works compared here we found no earlier
quasipolynomial bound for two unknown connected factors on arbitrary
explicit targets.

The input occupies \(\Theta(N\log(2N))\) bits in the usual fixed-width
encoding. For \(N<4\) the answer is negative. All logarithms below are
natural. The search has three parts. A polynomial list describes how the
periodic states could fit into a product grid. Two paths in the observed
system then reduce every extension to factoring a multiset of whole
sibling trees. Section~\ref{account} counts the resulting search tree,
including every failed trial. Sections~\ref{encoding}--\ref{multiplicities}
prove the local arithmetic estimate used in that count.

\section{Periodic states and predecessor paths}
Let \(h\) be the largest distance of a state of \(B\) to its cycle. Write
\(T_j(B,v)\) for the rooted tree of predecessor walks of length at most
\(j\) ending at \(v\). Its width at depth \(j\) is
\(w_j(B,v)=|(f^j)^{-1}(v)|\). The root of the tree is the walk of length
zero. Each state determines at most one walk of a given length, so the
tree has at most \((j+1)N\) vertices. Trees multiply by pairing vertices
at equal depth. In particular \(T_j(X\times Y,(u,v))=T_j(X,u)T_j(Y,v)\),
up to rooted isomorphism. A forest here is a multiset of rooted trees.
Products distribute over multiplicities. Nonempty forests all of whose
trees have height \(j\) admit cancellation and polynomial-time division
by a specified forest of that height. Adjoin a single root over all the
trees in each forest, apply finite tree division, remove the added root,
and verify the product \cite[Sec.~4]{ng}. We use this operation only with
the specified height and verify each division by multiplication.

\subsection*{A polynomial list of possible phase grids}
Two connected
factors of cycle lengths $p,q$ give $g=\gcd(p,q)$ components with the
same cycle length $\lambda=\operatorname{lcm}(p,q)$. Count \(g\) from the target. Reject unequal observed cycle lengths.
The cyclic states form a $p\times q$ grid whose transition increases
both indices by one. Enumerate the ordered divisors \(p,q\mid \lambda\) with
\(\operatorname{lcm}(p,q)=\lambda\) and \(pq=g\lambda\). When $g=1$, the grid
is determined by forward iteration from any chosen cyclic state.
The following construction handles unbounded $g$.

\begin{auxlemma}[Anchored phase reconstruction]\label{phasegrid}
For fixed periods, choose a physical cyclic state \(b_*\) as cell
\((0,0)\). The two rooted types \(P_{-1}Q_0,P_0Q_{-1}\) defined below
determine at most one array of cell types. Any two placements of this
array that respect the dynamics and anchor differ by an automorphism
of the target fixing \(b_*\).
\end{auxlemma}
\begin{proof}
Choose a cyclic state $b_*$, put $J=h+\lambda+2$, and form the multiset
$\mathcal U$ containing $e_b=T_J(B,b)$ once for each physical cyclic state.
Write $e_0=e_{b_*}$. In a true product index $b_*=(x_0,y_0)$, and write
$P_i=T_J(X,x_i), Q_l=T_J(Y,y_l)$. The two genuine axes are the
sequences with terms $u_i=P_iQ_0$ and $v_l=P_0Q_l$. Every such term
belongs to the support of $\mathcal U$ because the whole grid occurs in $B$.

For cyclic profiles $e$ let $\kappa(e)$ be the cut at $J-1$ and
$\pi(e)$ its unique child reaching that height, the cycle predecessor.
Both operations preserve products on these profiles. Furthermore
$\kappa$ separates distinct types in $\mathcal U$: tracing the cycle predecessor
for $\lambda-1$ steps displays the complete off-cycle decorations of all $\lambda$
phases: after at most \(\lambda-1\) steps the remaining depth of the cut is
at least \(J-1-(\lambda-1)=h+2\). All transient branches at that phase have height at
most \(h-1\) and the cyclic predecessor is recognizable. Explicitly,
\[
  \pi(P_iQ_l)=\kappa(P_{i-1})\,\kappa(Q_{l-1}).
\]
Guess the single term $u_-=P_{-1}Q_0$ directly from $\mathcal U$.
The predecessor $u'$ of a term $u$ must satisfy
\[
               \kappa(u')\pi(e_0)=\pi(u)\kappa(u_-).
\]
Indeed for $u=P_iQ_0$ both sides are the product of the two cuts at the
preceding $X$ phase $i-1$ and the preceding $X$ phase $-1$, and the
two $Y$ phases $0,-1$. Cancellation and injectivity of $\kappa$ give
at most one $u'$ in the entire dictionary $\mathcal U$. Trace $p$ steps from
$e_0$, checking the return. Recover the second axis by guessing
$P_0Q_{-1}$ from $\mathcal U$ and applying the analogous $q$-step test.
Use $e_{i,l}e_0=u_i v_l$ to read off all cell types. For each
diagonal orbit match its word of types, up to rotation, to an unused
physical component, respecting $b_*$ on its orbit. Match the anchored orbit
first. Each orbit uses one entire cycle of length \(\lambda\). Matching
within the remaining word classes succeeds exactly when their
multiplicities agree. A placement is then a type-preserving bijection
from the \(pq=g\lambda\) cells to the cyclic states that commutes with
the transition and sends \((0,0)\) to \(b_*\).
For two placements \(\sigma,\sigma'\), the permutation
\(\sigma'\sigma^{-1}\) commutes with the transition and fixes \(b_*\).
At each cyclic state, the cyclic predecessor is the only child of
\(T_J\) reaching height \(J-1>h-1\). Its other children give all the
attached transient branches. Equal \(T_J\)-types therefore give an
isomorphism between the attached rooted trees. These trees are disjoint
at distinct cyclic states, so the isomorphisms extend the permutation
to an automorphism of \(B\). It commutes with the successor map and
therefore carries possible guide endpoints and their predecessor levels
to corresponding endpoints and levels of the same widths. Each feasible
ordered guess thus needs only one greedy placement. There are at most
\((g\lambda)^2\) guesses per period pair, and reconstruction takes
polynomial time per guess.
\end{proof}

\subsection*{One extension on a fixed grid}
Fix a grid and a cyclic cell \(b_*\). Put \(H=h+1\). Each factor in a
true product has transient depth at most \(h\), by pairing each of its
states with a cyclic state in the other factor. Enumerate two ordered
endpoints \(z_1,z_2\) satisfying \(f^H(z_i)=b_*\). They determine two
paths \(v_{i,j}=f^j(z_i)\), \(0\le j\le H\), in the physical input.
Ties in any choice of a minimum below require no further enumeration,
because every endpoint is already tried.

In a true product choose guide 1 by following the cycle backwards in
\(X\), while in \(Y\) choosing, at every step, a child with minimum
positive width at the remaining bottom level. Guide 2 interchanges the
two roles. For the step \(j\to j+1\), start at the
\((H-j-1)\)-st cyclic predecessor of \(b_*\), say \((x_a,y_b)\).
By induction the radius-\(j\) marks \(T_j\) at every factor phase are
known. An active child is a predecessor whose tree reaches level \(j\);
we retain its whole tree cut at that level. Let \(\mathcal O_0,\mathcal O_1,\mathcal O_2\) be the observed
active child forests at the cyclic cell, at \(v_{1,j+1}\), and at
\(v_{2,j+1}\), respectively. For the true guides,
\[
          \mathcal O_0=A V,\qquad \mathcal O_1=A C,\qquad \mathcal O_2=V D .
\]
Here \(A,V\) are the active child forests of \(x_a,y_b\).
\(C,D\) come from the moving \(Y,X\) coordinates of the respective
guides. A designated member \(c_0\in C\) is obtained by dividing
\(T_j(B,v_{1,j})\) by the known mark at \(x_{a-1}\).
Likewise dividing \(T_j(B,v_{2,j})\) by the mark at \(y_{b-1}\)
gives \(d_0\in D\). These are tree types, so repeated copies require
no choice of their identities. Compute
\[
                       E=(\mathcal O_1\mathcal O_2)/\mathcal O_0 .
\]
In a true product \(E=CD\). Reject if the anchored product tree
\(c_0d_0\) does not occur in \(E\). Its mass \(m=\mass(E)\) counts trees
with multiplicity. Each possible continuation is obtained by finding an
ordered split \(E=CD\) containing the specified members, then computing
\(A=\mathcal O_1/C,\ V=\mathcal O_2/D\). Failed divisions, missing members, and inconsistent
products are rejected.
For a fixed grid, endpoint pair and level, all three observed forests
come from specified states of \(B\). Thus \(E\), when it exists, and
its mass can be computed once for the entire level. The anchors supplied
to the local splitter and the subsequent mark checks depend on the node.

To build \(T_{j+1}(X,x_a)\), subtract the \((j-1)\)-cuts of \(A\)
from the children of the old \(j\)-mark. The remainder consists of
complete shorter branches. Attach these and the trees of \(A\) to a
new root. At \(j=0\) all children are active and there is no subtraction.
Apply the same rule to \(V\). The resulting marks of the distinguished
cell determine every other mark by division along its row and column.
Check the product at every cell, consistency with the preceding cuts,
and the inclusion of the appropriate cyclic predecessor marks.
All these operations are deterministic given one local split. Reject any
prospective radius-\(k\) factor mark exceeding \((k+1)N\) vertices or
maximum degree \(N\); this also controls the cost of false partial paths.

Initially the \(0\)-marks are single vertices. At radius \(H\) remove
the cyclic predecessor child at each factor phase. It is the unique
child reaching height \(h\) in a true factor mark. The remaining
children are complete transient branches. Close the two cycles, check
connectedness, sizes and the product against the original table. The last
test uses the cyclic word of the canonically encoded attached trees in
each component, up to rotation, and compares multisets of component
types. These tests prove soundness. The grid, the two endpoints and the
local split along every true factorization occur in the search, proving
completeness once the local enumeration is established. Stopping at the
first success gives one witness. Exhaustion certifies a negative answer.

\section{From local choices to the whole search tree}\label{account}
The following calculation is for a fixed grid and one fixed pair of
physical endpoints. It applies before any choices of factor marks.

\begin{lemma}[Observable level budgets]\label{budget}
Set \(W_{i,j}=w_j(B,v_{i,j})\) and
\[
       \beta_j=\prod_{i=1}^2
            \left\lfloor W_{i,j+1}/W_{i,j}\right\rfloor ,
       \qquad 0\le j<H .
\]
For every pair of endpoints, \(\beta_j\ge1\) and
\(\prod_{j=0}^{H-1}\beta_j\le w_H(B,b_*)^2\le N^2\).
On the two minimum-width guides of a true factorization, \(m\le \beta_j\)
at every level.
\end{lemma}
\begin{proof}
If \(f^j(u)=v_{i,j}\), then \(f^{j+1}(u)=v_{i,j+1}\). The sets being
counted are nested on every physical path, including a wrong guess.
Also \(W_{i,0}=1\) and \(W_{i,H}=w_H(B,b_*)\). Drop the floors and
telescope to obtain the first assertion. For guide 1 let \(y_{\min}\) be its selected
moving-coordinate child and \(u\) any active child of the same parent.
Pair both with the cyclic predecessor \(x_{a-1}\). Minimality gives
\[
  w_j(X,x_{a-1})\,w_j(Y,u)
   \ \ge\ w_j(X,x_{a-1})\,w_j(Y,y_{\min})=W_{1,j}.
\]
Distinct physical \(u\)'s give disjoint sets of bottom vertices in the
tree of \(v_{1,j+1}\), even if their rooted types agree.
Thus \(\mass(C)\le\lfloor W_{1,j+1}/W_{1,j}\rfloor\).
Guide 2 gives the analogous bound for \(D\). Multiply them and use
\(\mass(E)=\mass(C)\mass(D)\).
\end{proof}
The algorithm prunes the current node if \(E\) does not exist, is empty, or
\(m>\beta_j\), \emph{before} calling the local splitting algorithm. This
check preserves a minimum-width witness for every genuine factorization.
An arbitrary endpoint need not itself satisfy the minimum-width rule.
One can also use the slightly weaker integer cap
\(\widehat{\beta}_j=\lfloor\prod_i(W_{i,j+1}/W_{i,j})\rfloor\).
The same proof applies with \(\widehat{\beta}_j\) throughout, since
\(\beta_j\le\widehat{\beta}_j\le\prod_i(W_{i,j+1}/W_{i,j})\).

\begin{proposition}[Local trial count]\label{local}
In the pivot enumeration, a complete trial specifies a pivot tuple, a
dictionary shift and a positive integer content. A pivot tuple or a
shift rejected before the next choice counts as one trial ending there.
If \(m>1\) and \(E\) has only one tree type, a trial tests one multiplicity.
For \(m=1\) there is at most one trial, the product test for the two
designated trees. For \(m\ge2\) the number of trials is at most
\[
        m^{K_0}(1+K_1\ell)^{\,K_1\ell^2\log(2m)},\qquad \ell=\log(2N).
\]
Here \(K_0,K_1\) are absolute constants. Setup and testing one trial
each cost \(N^{O(1)}\) bit operations, including a trial rejected
after exact forest division.
All genuine anchored splits are returned.
\end{proposition}
The proof is given below. Every forest in its input has polynomial size:
each \(\mathcal O_i\) is observed in \(B\), and
\(\mathcal O_1\mathcal O_2\) is an explicit product. Its maximum number
of children is at most \(N^2\), since numbers of children multiply.
Whenever local enumeration is reached, division has verified
\(\mathcal O_0 E=\mathcal O_1\mathcal O_2\), with nonempty
\(\mathcal O_0\) of the prescribed height \(j\).
Fix a length-\(j\) path in one tree of \(\mathcal O_0\). Pair every
vertex of \(E\) with the vertex at the same depth on this path. This
embeds the forest vertices into the dividend. Every vertex of \(E\)
with children is paired with a path vertex having at least one child.
Its degree is therefore at most the degree of the paired product vertex.
Consequently \(\Delta(E)\le N^2\) and the total size is bounded by that
of the dividend, also on an incorrect grid or guide.

\begin{proposition}[Whole-tree bound]\label{count}
The complete computation on one grid and one endpoint pair, including
unsuccessful guesses, takes \(\exp(O(\ell^3\log\log(4N)))\) bit operations.
\end{proposition}
\begin{proof}
Let \(b_j=1\) if \(\beta_j=1\), and otherwise set
\(b_j=\beta_j^{K_0}(1+K_1\ell)^{K_1\ell^2\log(2\beta_j)}\).
By the rejection rule and Proposition~\ref{local}, every node at level
\(j\) makes at most \(b_j\) trials. A complete trial decodes at most
one left forest. Exact division determines its partner, and the subsequent
mark checks are deterministic. Each trial therefore creates at most
one successor. Write \(Q_j\) for the number of nodes and \(A_j\) for
the number of trials at depth \(j\). Then \(Q_0=1\) and
\[
       Q_{j+1}\le A_j\le Q_j b_j\le\prod_{u=0}^{j} b_u .
\]
If a trial yields an exact quotient and fails only at the right anchor,
it contributes one to \(A_j\) and zero to \(Q_{j+1}\). A node pruned before
enumeration pays for setup. For a common polynomial \(P\) bounding setup,
one trial with its mark checks, and verification at a leaf, the total time is at most
\[
        P(N)\left(\sum_{j=0}^H Q_j+\sum_{j=0}^{H-1} A_j\right)
        \le P(N)(2H+1)\prod_{j=0}^{H-1} b_j .
\]
In particular a run of unit budgets costs at most its length times
the polynomial cost per node for each path entering the run.

By Lemma~\ref{budget},
\[
 \sum_j\log \beta_j\le 2\log N,\qquad
 \sum_{j:\beta_j\ge2}\log(2\beta_j)\le2\sum_j\log \beta_j\le4\log N .
\]
Taking logarithms gives
\[
 \log\prod_j b_j\le 2K_0\log N+
           4K_1\ell^2\log N\,\log(1+K_1\ell)
       = O(\ell^3\log\log(4N)).
\]
Since \(H\le N\), the extra polynomial factor is absorbed. There are
at most \(N^2\) endpoint pairs per grid and polynomially many grids.
This proves the time bound in Theorem~\ref{main} once
Proposition~\ref{local} is proved. For enumeration, canonicalize the
two output tables and remove duplicates by sorting their strings; the
additional logarithm of the number of records preserves the time bound.
\end{proof}

\paragraph{Dependencies of the decision procedure.}
The final product test certifies every returned pair. Exhaustion
certifies a negative answer because Lemma~\ref{phasegrid} preserves a
placement for each true pair, Lemma~\ref{budget} preserves suitable
guides, and the anchored enumeration recovers each genuine local split
by Lemma~\ref{dictionary}, cancellation and exact division. In
Section~\ref{multiplicities}, for any fixed positive integer \(\tau\)
and separating grade \(\gamma\), a genuine split supplies a solution
within the actual specialized multiplicities; the dictionary shift and
integer content recover the forest. In particular \(\tau=1\) suffices
for exhaustive search with those ranges. The norm gap, the factor and
dimension bounds, and the choice of a slice with short ranges give the
stated running time. Section~\ref{weighted} also proves that the
bounded search for such a slice always succeeds.

\section{A finite additive encoding with a uniform gap}\label{encoding}
In the local forest \(E\), let \(\Delta\) denote the maximum number of
children at a vertex. We construct labels for its observed tree types
and prove the identities needed to encode a product of two unknown forests.

\begin{auxlemma}[Uniform gap for rational-function coordinates]
Put \(\mathcal H=\QQ(z)^\times/\{\pm z^k:k\in\mathbb Z\}\).
Represent a class by \(A/B\) with nonzero integral Laurent polynomials
coprime over \(\QQ\) and jointly primitive over \(\mathbb Z\).
With \(\mu_{\mathbb T}\) the normalized Haar measure of the unit circle,
\[
 \mathfrak h([A/B])=\int_{\mathbb T}\log\max(|A(z)|,|B(z)|)\,d\mu_{\mathbb T}(z)
\]
is a symmetric, subadditive length, homogeneous under integer powers.
Every nonidentity class has length at least \(\delta=\log\theta\),
where \(\theta>1\) is the real root of \(t^3-t-1\).
\end{auxlemma}
\begin{proof}
Changing representatives multiplies numerator or denominator by signed
monomials of modulus one. Inversion interchanges them and reduced
positive powers remain reduced. For multiplication, the pointwise
maximum of the product pair is at most the product of the maxima.
Cancelling a common integral factor subtracts its nonnegative
logarithmic Mahler measure, including any common integer content.
This proves subadditivity. Write \(m_{\mathbb T}(P)\) for the mean of
\(\log|P|\) on the appropriate torus. Jensen's formula in \(y\) gives
\(\mathfrak h([A/B])=m_{\mathbb T}(A(z)+yB(z))\).

Call a Laurent polynomial reciprocal if simultaneous inversion of its
variables reproduces it up to a signed monomial. A nonreciprocal
univariate integer Laurent polynomial has logarithmic measure at least
\(\delta\): some primitive irreducible factor is nonreciprocal. After
stripping off powers of \(z\), a leading coefficient of absolute value
at least two already gives this bound; otherwise Smyth's theorem
applies to the monic associate \cite{smyth}. All remaining integer
factors have nonnegative logarithmic measure.

The multivariate nonreciprocal bound is due to Boyd \cite{boyd}.
We give the specialization argument for the bivariate case used here.
For bivariate nonreciprocal \(P\) with support \(S_0\), the maps
\(\lambda_n(i,j)=i+nj\) are injective on both \(S_0\) and \(S_0+S_0\)
for all sufficiently large \(n\). Reciprocity of \(P(t,t^n)\) would
pair its support points by reflection in the midpoint of its extreme
exponents, with a common coefficient sign. Let \(p,q\in S_0\) lift those
extremes. Every reflected pair \(u,v\) satisfies
\(\lambda_n(u+v)=\lambda_n(p+q)\), hence \(u+v=p+q\).
This would give reciprocity of \(P\) with the same sign.
Consequently \(m_{\mathbb T}(P(t,t^n))\ge\delta\) for large \(n\).
Lawton's specialization theorem \cite{lawton} gives convergence to
\(m_{\mathbb T}(P)\), since the shortest nonzero integral relation for
\((1,n)\) has sup norm \(n\).

For reciprocal \(P=A+yB\), its \(y\)-support \(\{0,1\}\) forces
\(B(z)=\pm z^k A(z^{-1})\). Since the coefficients are real,
\(\mathfrak h([A/B])=m_{\mathbb T}(A)\). If \(A\) is nonreciprocal,
the univariate result applies. If \(A\) is reciprocal then \(A/B\)
is a signed monomial. The identity has length zero. Finally, a polynomial
with nonnegative integer coefficients of sum \(d\ge1\) represents a
class of length at most \(\log d\) by the pointwise bound on the circle.
\end{proof}

\begin{auxlemma}[Encoding finite dictionaries of equal-height trees]\label{dictionary}
For a finite family of explicitly given height-\(k\) tree types there
is a deterministic polynomial-bit construction of integer coordinates
for their labels with the following properties. The ideal label map is
a monoid homomorphism on all trees of the given height. It is injective
on the observed dictionary. Its norm on observed labels is at most
\(\log\max(2,\Delta)\), and every nonzero element of the subgroup
generated by them has norm at least \(\delta\). The computed coordinates
are global homomorphisms and are faithful on this subgroup, where they
carry the transported norm.
\end{auxlemma}
\begin{proof}
For each \(j\le k\), let \(\mathcal T_j\) consist of the height-\(j\)
cuts at all input vertices whose subtrees reach that height. A cut
keeps every vertex within its radius, including leaves on shorter
branches. Every
iterated subtree and cut so obtained is specified by an original
vertex and a remaining radius. The dictionaries have polynomial
total size. Put \(G_0=\{0\}\), with the unique label at height zero.
Inductively, at each previously constructed height \(j\) fix an integral
homomorphism \(g_j:G_j\to\mathbb Z\) distinguishing the labels of
\(\mathcal T_j\), as constructed below. Order \(G_j\) first by \(g_j\)
and resolve ties by a fixed translation-invariant total order.
For example, coordinates in \(\mathcal H\) are the prime valuations of
the absolute leading scalar and the multiplicities of the monic
irreducibles over \(\QQ\) other than \(z\). Lexicographic comparison
in a fixed enumeration, iterated for finite products, gives such an order.

Write \(\phi_j\) for the ideal height-\(j\) label. For a tree \(T\)
of height \(d>0\), let \(S_j(T)\) be the nonempty multiset of
height-\(j\) cuts of its children that reach height \(j\), for \(j<d\).
With \(G_d=\prod_{j<d}(\mathcal H\times G_j)\), define \(\phi_d(T)\) by
putting in its \(j\)-th slot
\[
 \left(\left[\sum_{u\in S_j(T)} z^{g_j(\phi_j(u))}\right],
               \min_{u\in S_j(T)}\phi_j(u)\right).
\]
The formulas apply to every height-\(d\) tree once the dictionary fixes
the grades. The active cuts of a product are all pairwise products of
the active cuts of the factors, with multiplicity. By induction the
first entries multiply in \(\mathcal H\), and translation invariance
makes the minima add in \(G_j\). The unit path has zero label in
additive notation. This proves the global homomorphism property.

On an observed tree every active cut belongs to \(\mathcal T_j\). Its
grade identifies it in the preceding dictionary. The minimum label
fixes the least exponent of the polynomial, recovering the graded
histogram from its class since the coefficients are positive. Thus all
the multisets \(S_j(T)\) are known. Descend from \(j=d-1\) to zero,
subtracting from \(S_j(T)\) the cuts of all taller children already
recovered. The remainder consists exactly of the children of height
\(j\). Their union determines \(T\). Give \(G_d\) the maximum of its
coordinate lengths. Each histogram has coefficient sum at most \(\Delta\),
and the minimum entry is an observed lower-height label. Induction gives
the radius bound. A nonzero coordinate has length at least \(\delta\),
proving the gap.

To construct the grades, at height \(d\) use the scalar and polynomial
valuations of each histogram and the previously retained coordinates
of each minimum. These are integer homomorphisms on all of \(G_d\).
Store only valuations present somewhere in \(\mathcal T_d\). The rows
are jointly injective on the subgroup generated by its labels: omitted
valuations vanish there, and each minimum entry belongs to the subgroup
generated at its earlier height. Take a maximal rationally independent
subset of the rows evaluated on the observed columns. A vector vanishing
on these rows also vanishes on all original rows on the generated subgroup.
This proves faithfulness. The retained rows themselves remain defined on
the entire ideal group, so using them as grades requires no extension
from a finite-index subgroup.

For \(n_d=|\mathcal T_d|\) distinct observed columns, take a linear
combination of the retained rows with integer weights in
\([0,\binom{n_d}{2}]\). Choose the weights sequentially: the last differing
row of each pair forbids at most one weight there. This gives \(g_d\).
Each scalar valuation is bounded by \(\Delta\). A histogram with \(s'\)
terms has multiplicity at most \(s'-1\) at any nonzero root, by the
Vandermonde matrix of its exponents applied to Euler derivatives of
orders \(0,\ldots,s'-1\). All retained entries are consequently bounded
by \(\max(2,\Delta)\), including those of earlier minima, with at most
\(n_d\) retained rows per height. Grades, shifted univariate degrees and
coefficient bit lengths are polynomial in explicit input size uniformly
over heights. Factor the leading integers by trial division and the
univariate polynomials over \(\QQ\) by deterministic polynomial-bit
factorization \cite{lll}. The algorithm stores the retained rows and
histograms of the finite dictionaries. On every observed active cut,
\(g_j\) already separates distinct dictionary types, so ties have
identical labels. The ideal tie-breaking order defines the homomorphism
on arbitrary trees. Computing labels of unobserved trees is unnecessary.
\end{proof}
In particular the identity \((cd)(c_0d_0)=(cd_0)(c_0d)\) passes to
the computed coordinates. All four entries \(cd,c_0d_0,cd_0,c_0d\)
are observed product types when an anchored split exists. The algorithm
labels these observed types and recovers a proposed axis by tree division.

\paragraph{Sharpness on observed labels.}
Take two height-two trees each with three star children, of leaf counts
\((1,16,32)\) and \((1,2,32)\), respectively. The height-one dictionary
also contains the three-leaf star obtained by cutting the roots. The
grade \(v_2+2v_3\) on star degrees separates the whole dictionary and
agrees with \(v_2\) on the four relevant powers of two. In the height-two
labels the root counts and minimum entries agree. The remaining histograms
are \(1+z^4+z^5\) and \(1+z+z^5\). Cancelling their common factor
\(1+z+z^2\) leaves \(P/P^*\), where
\[
 P=1-z+z^3,\qquad P^*=1-z^2+z^3=z^3P(1/z).
\]
They are coprime, since \(P-P^*=z(z-1)\) and \(P(0)=P(1)=1\).
On the unit circle their moduli agree. The zeros of \(P\) are
\(-\theta\) and a conjugate pair of modulus \(\theta^{-1/2}\).
Hence the norm of this difference of observed labels is exactly
\(\log\theta=\delta\). The same holds for any positive integer multiple
of this grade by Haar invariance under \(z\mapsto z^e\).

\section{Bounding the number of factors by a Newton polytope}
Let $\Lambda$ be the lattice generated by the observed label differences.
Translate the support by one of its points. The difference vectors
have norm at most $R=2\log\max(2,\Delta)$. The group norm extends
to a genuine norm on $\Lambda\otimes_{\mathbb Z}\mathbb R$: extend first
homogeneously and continuously from rational vectors. If there were
a nonzero kernel direction, the unit ball of the seminorm would contain
cylinders of arbitrarily large volume, contradicting the lattice gap
by Minkowski's convex body theorem applied to a ball of radius below
$\delta$. Only the finite-dimensional space spanned by the input is used.

\begin{lemma}\label{width}
If a Laurent polynomial on $\Lambda$ has $s$ support points in a norm ball
of radius $R$ and nonzero lattice vectors have length at least
$\delta$, the number $k$ of nonmonomial irreducible factors over
$\CC$, counted with multiplicity, is at most
\[
              8(R/\delta)^2\log(2s).
\]
\end{lemma}
\begin{proof}
From each of the $k$ nonpoint Newton polytopes choose a segment with
distinct lattice endpoints and difference $v_i$. Their Minkowski sum,
up to translation, lies inside the Newton polytope $P$ of the product.
Indeed Newton polytopes add under multiplication over a field.
Take real dual norm-one functionals $\beta_i$ satisfying
$\beta_i(v_i)=\|v_i\|\ge\delta$. For independent random signs define
$\beta=\sum_i\epsilon_i\beta_i$. Conditioning on all signs except
$\epsilon_j$ gives $\mathbb E|\beta(v_j)|\ge|\beta_j(v_j)|$.
The expected width of the sum of segments is therefore at least $k\delta$.
At each of the $s$ input points the random sum has exponential-moment
bound $\mathbb E e^{t \beta(x)}\le e^{t^2 kR^2/2}$. The maximum of the
$2s$ signed point evaluations has expectation at most
$R\sqrt{2k\log(2s)}$. Twice this bounds the expected width of $P$.
Squaring yields the stated bound. Random signs are used only in this proof.
\end{proof}

\section{A deterministic linear system for local multiplicities}\label{multiplicities}
Ruppert and Gao relate polynomial factorisation to linear differential
equations in two variables \cite{ruppert,gao}; Shaker uses closed forms
for reduced polynomials in several variables \cite{shaker}. Here the
unknowns used for enumeration are multiplicities after specialization.
Proposition~\ref{linear} bounds the dimension of this projected space
in terms of the factors over the original lattice.

Represent the auxiliary forest \(E\) by its Laurent polynomial
\(\mathcal P=\sum_{v\in S}n_v X^v\in\QQ[\Lambda]\), after translation
taking the observed type \(c_0d_0\) to the origin. For a genuine split
\(E=CD\), apply the additive labels to
\((cd)(c_0d_0)=(cd_0)(c_0d)\).
The two axes are then supported at differences of observed points
from the origin, so their positive Laurent polynomials multiply to
\(\mathcal P\) in this ring. Dividing each observed type by \(d_0\) gives
the dictionary \(\mathcal D\subseteq S\) of possible left-axis points
and their physical trees. An axis tree \(c\) can itself be unobserved.
Its relative label \(\phi(c)-\phi(c_0)\) equals the observed difference
\(\phi(cd_0)-\phi(c_0d_0)\) in \(\Lambda\), where \(\phi\) denotes the
ideal label. If two candidate trees give the same computed point,
faithfulness on \(\Lambda\) and injectivity on observed types give
\(cd_0=c'd_0\). Cancelling the fixed height-\(j\) tree \(d_0\) yields
\(c=c'\). The other axis uses \(c_0\) in the same way. Thus the lookup
is unique even when the decoded tree lies outside the dictionary of
observations.

The fixed-anchor argument separates the active sibling cuts compared within
each minimum in Lemma~\ref{dictionary}. When constructing the observed
dictionary, cuts of the same radius may come from different depths, and
the separating grade distinguishes their observed types directly.
Fix a path \(w_0,\ldots,w_j\) of length \(j\) in \(d_0\), a depth \(s\),
and a cut radius \(k\le j-s\). For any active \(k\)-cut \(u\) at a
node \(x\) of depth \(s\) in \(c\), let \(v\) be the \(k\)-cut below
\(w_s\). Then \(v\) has height \(k\) and \(uv\) is the observed cut
at \((x,w_s)\) in \(cd_0\). The same \(v\) works for every such \(u\).
If \(g_k(u)=g_k(u')\), additivity gives \(g_k(uv)=g_k(u'v)\).
Separation on \(\mathcal T_k\) and cancellation of \(v\) give \(u=u'\)
up to isomorphism. Thus a minimum among active siblings can tie only
on copies of the same type. Cuts at different depths may have equal grades.

\paragraph{The intrinsic lattice.}
Let \(r=\operatorname{rank}\Lambda\). The case \(r=0\) is the singleton
case described below. Retain \(r\) integer coordinate rows
\(\alpha_i:\Lambda\to\mathbb Z\) independent over \(\QQ\), and denote
their combined map by \(\alpha\). The table of point sums in
\(\alpha(\Lambda)\subseteq\mathbb Z^r\) is an isomorphic representation
of \(\Lambda\). Its index may exceed one. For example, with
\(\Lambda=2\mathbb Z\), the element \(1+X^2=1+u\) has one absolute
factor in the intrinsic coordinate \(u=X^2\), and two absolute factors
after adjoining \(X\). All factor counts below use \(\CC[\Lambda]\).
Computations use integer row values and equality of point sums.

On this group algebra let \(\mathcal E_i X^v=\alpha_i(v)X^v\).
These commuting Euler derivations span the invariant derivations.
Their dual invariant forms \(\eta_i\) satisfy
\(dX^v/X^v=\sum_i\alpha_i(v)\eta_i\). Choose a small integer grade
\(\gamma(v)=\sum_i\gamma_i\alpha_i(v)\) separating \(S\).
Write \(\sigma\) for a second integer grade and \(\tau\) for a positive
integer. The curve used in the algorithm has pullback
\[
             \psi(X^v)=\tau^{\sigma(v)}t^{\gamma(v)}.
\]
The single pair \((\sigma,\tau)\) used for enumeration is chosen in
Section~\ref{weighted}. Positivity gives \(\psi(\mathcal P)\ne0\).
After removing its monomial and scalar, write its rational
factorization as \(\prod_\nu\pi_\nu^{m_\nu}\).
No \(\pi_\nu\) has zero as a root.

Take numerator polynomials \(H_i\) with unknown rational coefficients
on \(S\), an unknown scalar \(\lambda_0\), and unknown \(z_\nu\).
Use the rational linear system
\[
\begin{split}
\mathcal P(\mathcal E_i H_j-\mathcal E_j H_i)
     &=H_j\mathcal E_i\mathcal P-H_i\mathcal E_j\mathcal P\quad(i<j),\\
\sum_i\gamma_i\,\psi(H_i)/\psi(\mathcal P)
     &=\lambda_0+\sum_\nu z_\nu\,t\pi_\nu'/\pi_\nu .
\end{split}
\]
Compare the first equations on \(S+S\), and the second after
multiplication by \(\psi(\mathcal P)\). A Laurent monomial clears
negative univariate exponents. For a positive Laurent factor
\(V\) from a genuine split, \(H_i=(\mathcal P/V)\mathcal E_i V\)
is supported in \(S\), by positivity of the undifferentiated
convolution. The form \(\omega=\sum_i(H_i/\mathcal P)\eta_i\) is
then \(dV/V\); the second equations hold with \(z_\nu\) the
multiplicities in \(\psi(V)\).

\begin{auxlemma}[Closed forms on the intrinsic torus]\label{torus-forms}
Choose an integral basis \(e_1,\ldots,e_r\) of \(\Lambda\) and put
\(x_i=X^{e_i}\). Let \(f_1,\ldots,f_k\) represent the distinct
nonmonomial irreducible factors of \(\mathcal P\) in \(\CC[\Lambda]\).
On \(A=\CC[\Lambda][1/\mathcal P]\), each closed regular one-form has
an expression
\[
       dg+\sum_{i=1}^r a_i\,\frac{dx_i}{x_i}
           +\sum_{j=1}^k b_j\,\frac{df_j}{f_j},
       \qquad g\in A,\quad a_i,b_j\in\CC .
\]
\end{auxlemma}
\begin{proof}
Multiply each \(f_j\) by a Laurent monomial so that it is a polynomial
\(p_j\) with minimum exponent zero in every variable. Each \(p_j\)
is irreducible in \(\CC[x_1,\ldots,x_r]\): it has no coordinate
factor, and any other polynomial factorization would survive
localization at the coordinates. Distinct \(p_j\)'s are nonassociate.
For \(g_0=x_1\cdots x_r\prod_j p_j\) we have
\[
        A=\CC[x_1,\ldots,x_r,1/g_0].
\]
Indeed inverting \(\mathcal P\) in the Laurent ring inverts every \(p_j\);
inverting \(g_0\) in the polynomial ring also inverts every coordinate.
This identifies the open torus complement with the affine principal
open set \(g_0\ne0\), including its complex of regular differentials.
Bürgisser--Scheiblechner \cite[Sec.~5.1.1, Theorem~5.3]{bs}, over
\(\CC\), give a basis of its first algebraic de Rham cohomology by the
logarithmic differentials of the distinct irreducible factors of \(g_0\).
The thesis states this basis theorem on p.~107 and proves it in
Section~8.3, pp.~111--112 \cite[Theorem~8.3]{scheiblechner}.
Their statement allows positive powers of these factors; the localization
already depends only on the reduced zero set. Subtracting a constant
linear combination of the basis from a closed form leaves \(dg\) with
\(g\) in the localized ring, by the definition of that cohomology.
Replacing \(p_j\) by \(f_j\) only changes the coordinate logarithms.
\end{proof}

\begin{proposition}\label{linear}
The rational dimension of the projection of the linear system to
the \(z\) coordinates is at most the number of distinct nonmonomial
absolute irreducibles of \(\mathcal P\) in \(\CC[\Lambda]\).
\end{proposition}
\begin{proof}
Extend scalars to \(\CC\). The first equations say
\(d\omega=0\), as the \(\mathcal E_i\) commute and the \(\eta_i\)
are closed. Apply Lemma~\ref{torus-forms}. The curve maps \(A\) to
\(\CC(t)\): the coordinates map to nonzero Laurent monomials, and
\(\psi(\mathcal P)\ne0\). In particular every \(\psi(f_j)\) is a
nonzero rational function. In the intrinsic basis, \(d\log\psi(x_l)
=\gamma(e_l)\,dt/t\). The matrix \((\alpha_i(e_l))_{i,l}\) is
invertible over \(\QQ\); its defining equations for the \(\eta_i\)
therefore give \(\psi^*\eta_i=\gamma_i\,dt/t\). This identity includes
the weighting by \(\tau^{\sigma(v)}\).

For each \(\pi_\nu\), take one complex root \(\xi_\nu\ne0\).
Rational irreducibles in characteristic zero are separable and
distinct ones have disjoint root sets. The second equation, multiplied
by \(dt/t\), therefore gives
\[
 z_\nu=\operatorname{res}_{t=\xi_\nu}\psi^*\omega
       =\sum_{j=1}^k b_j\,\operatorname{ord}_{t=\xi_\nu}\psi(f_j).
\]
An exact rational differential has zero residue even when its primitive
has a pole there; each coordinate logarithm is a multiple of \(dt/t\).
The displayed formula bounds the dimension for \emph{every} solution
by \(k\). It allows distinct \(f_j\)'s to share specialized roots and
one \(f_j\) to split or acquire repeated roots. Projection of a rational
kernel commutes with extension of scalars, giving the same dimension
over \(\QQ\). The integral basis and the absolute factors were used
only in this proof.
\end{proof}

A rational basis of the projected space determines a set of coordinate
pivots. A pivot tuple fixes one full vector \(z\). For a genuine split
\(z_\nu\) is an integer in \([0,\min(m_\nu,m-1)]\), by the sparse
Vandermonde bound. There are \(O(r^2s^2)\) multivariate coefficient
equations and polynomially many univariate coefficients. Their entries
have polynomial bit length, and fraction-free elimination has polynomial
bit cost. If \(s=1\), dividing the sole observed type by \(d_0\) gives
the only possible \(C\)-type. Try its positive multiplicity up to \(m\)
and verify the opposite factor. If \(m=1\), test \(c_0d_0\) directly
and charge one trial.

\subsection{A second grade shortens the multiplicity ranges}\label{weighted}
Choose a second small linear integer grade \(\sigma\) so that
\((\gamma,\sigma)\) preserves noncollinearity of all noncollinear
triples in \(S\). For differences \(u,v\) of such a triple impose
\(\sigma(\gamma(u)v-\gamma(v)u)\ne0\); polynomially many hyperplanes
can be avoided by the same separating-weight procedure. Clear a
Laurent monomial from the planar polynomial
\[
        \mathcal B(t,y)=\sum_{v\in S}n_v\,t^{\gamma(v)}y^{\sigma(v)}.
\]
Every edge of its Newton polygon has at most \(1+2R/\delta\)
support points, since their lifts lie on one intrinsic lattice
line in the ball of radius \(R\). If the polygon is a segment,
take the entire segment as its face. Let \(\mu\) be the maximum
multiplicity of a nonzero root of any edge polynomial in the primitive
edge variable. The Vandermonde bound gives \(\mu\le2R/\delta\).
Compute \(\mu\) by univariate squarefree decomposition on the faces.
In rank one take \(\sigma=0\). Every nonmonomial factor has an edge
(or is supported on a segment). Choose a nonzero normal exposing that
edge or segment. Initial forms multiply, and the exposed face of the
planar product contains a nontrivial segment parallel to the chosen
edge. Its edge polynomial contains the corresponding initial factor,
with its multiplicity. This bounds all nonmonomial factor
multiplicities of the planar polynomial by \(\mu\).

There is a deterministically findable \(\tau>0\) for which
\(\mathcal B(t,\tau)\) has all nonmonomial multiplicities at most \(\mu\).
Write \(d_t,d_y\) for the two degrees. The extreme \(t\)-coefficients
are monomials in \(y\), so the \(t\)-degree is preserved at each
positive specialization and every common vertical factor is a
Laurent monomial. Let \(\mathcal B_{\mathrm{red}}\) be the primitive
squarefree part in \(t\) over \(\CC(y)\), chosen as the product
of the distinct positive-\(t\)-degree polynomial factors over
\(\CC[t,y]\). Put \(a=\deg_t\mathcal B_{\mathrm{red}}\ge1\).
Its extreme \(t\)-coefficients divide the corresponding monomials
of \(\mathcal B\), so its degree stays \(a\) at every positive \(\tau\).
Its resultant with \(\partial_t\mathcal B_{\mathrm{red}}\) is nonzero
by squarefreeness over \(\CC(y)\). The Sylvester matrix has \(2a-1\)
rows with entries of \(y\)-degree at most \(d_y\), giving a degree
bound of \((2a-1)d_y\le(2d_t-1)d_y\). Try the integers
\(\tau=1,\ldots,2d_td_y+1\), testing the actual multiplicities in
\(\mathcal B(t,\tau)\) by univariate gcds. Some trial avoids the
resultant's roots. There the reduced slice is squarefree of full
degree, so the specialized factors stay pairwise coprime and each
multiplicity is at most \(\mu\). When \(d_y=0\), after the monomial
shift the support is horizontal and the entire segment is the face.
Its edge polynomial gives the slice itself in the primitive horizontal
variable. If the exponents are compressed by their difference gcd
\(g\), the substitution \(u=t^g\) preserves nonzero root multiplicities
because \(g t^{g-1}\ne0\) there. Thus \(\tau=1\) is accepted even
when \(\mu>1\). All degrees and bit lengths are polynomial. The
resultant itself is not needed.

Factor the chosen slice, compute its projected space and enumerate
only its pivot tuples, solving linearly for all other \(z_\nu\).
After clearing denominators, Hadamard's bound gives polynomial bit
length for the minors in elimination and hence for the rational basis
in pivot coordinates. Its product with any trial tuple therefore has
polynomial bit length, including a vector that fails the following test.
Before taking any polynomial power, reject unless every coordinate
is integral and \(0\le z_\nu\le\min(m_\nu,m-1)\).
Take the candidate univariate product up to scalar and monomial.
Try its least support point \(v_0\in\mathcal D\), translate its
exponents by the shift determined by \(\gamma(v_0)\), and look up
their unique dictionary preimages \(v\); reject if any is absent.
Divide the coefficient at \(v\) by \(\tau^{\sigma(v)}\), clear
denominators, check the common sign and normalize to a positive
primitive integer vector. Now try the original forest's integer
content \(1,\ldots,m\). Reject a vector of total mass exceeding
\(m\) before expanding copies as trees. For the resulting left forest
\(C\), check \(c_0\in C\), compute \(D=E/C\) by exact forest division,
and check \(d_0\in D\) and \(CD=E\).

The weights \(\sigma(v)\), degrees and \(\log\tau\) are
polynomially bounded, so undoing the weighting and taking gcds
has polynomial bit cost, even for a rejected vector. Let \(P_*\)
be the primitive integral specialization with its monomial removed.
Every bounded subproduct has a primitive integral representative
\(Q\mid P_*\). Gauss's lemma and multiplicativity of Mahler measure give
\(\|Q\|_\infty\le 2^{\deg P_*}M(Q)\le 2^{\deg P_*}\|P_*\|_1\).
This controls partial products as well. Monic representatives
introduce a denominator no larger than the leading coefficient
of their primitive representative.

There are \(O(\ell^2\log(2m))\) coordinate pivots by
Lemma~\ref{width} and Proposition~\ref{linear}, since \(s\le m\)
and \(\Delta=N^{O(1)}\). Each pivot has at most \(1+\mu=1+O(\ell)\)
choices. For each pivot tuple there are at most
\(|\mathcal D|m\le m^2\) terminal trials. Indeed, a rejected prefix
stands for all its completions among the dictionary shifts and the
contents \(1,\ldots,m\). Distinct terminal trials have disjoint sets
of formal completions, and \(\mathcal D\) contains the point for \(c_0\)
because \(c_0d_0\) was checked in \(E\). The work on the at most three
choice steps of one trial has polynomial bit cost. Write \(|F|\) for
the number of vertices in a forest \(F\). Pairing a dictionary tree
with a full-height path in \(d_0\) embeds it in its observed product
tree, so it has at most \(|E|\) vertices. Thus
\(|C|\le m|E|\), and any exact quotient has \(|D|\le |E|\) by the same
path argument in \(C\). Exact division, the right-anchor test and
remultiplication all have polynomial bit cost even when the trial fails.
Every true split supplies a closed form \(dV/V\), so its pivot tuple
is tried. Its least dictionary point and original content are among
the choices, and exact division returns its partner. Each output
has passed multiplication of the actual forests. This proves
Proposition~\ref{local}.

\subsection*{A sharper count for continuations that pass the product test}
Let \(k\) be the number of nonmonomial absolute factors of the local
Laurent polynomial, counted with multiplicity. In \(\CC[\Lambda]\), unique
factorization gives at most \(\prod_i(e_i+1)\le2^{\sum_i e_i}=2^k\)
divisors modulo scalar and monomial units. For an admissible divisor,
the least support point under the separating grade belongs to a
dictionary of at most \(m\) points. This fixes the monomial shift once
one support point of the divisor is aligned. Primitive integral
normalization followed by an integer content between \(1\) and \(m\)
fixes its scale. Conversely, a verified \(C\) fixes its specialized
multiplicity vector, least support point and content, so it is reached
by a unique complete trial. Verified division determines \(D\).
Thus the number of genuine anchored children is at
most \(m^2 2^k\) when \(m\ge2\), and at most one when \(m=1\).
Lemma~\ref{width} and the same level-budget sum give
\(\exp(O(\ell^3))\) nodes in the tree of verified local continuations
per grid and endpoint pair. This gives a second cost calculation. Multiply
this node bound by the largest one-node cost in Proposition~\ref{local},
using \(m\le N^2\). The product again gives Theorem~\ref{main}, including
failed trials. The sharper node count thus gives no faster algorithm
without a corresponding improvement in local enumeration.

\section{Scope and reproducibility}
The bounds concern explicitly written successor tables. In particular
the argument allows both factor depths, the number of sibling types,
and the number of target components to grow. For an arbitrary
disconnected input, a negative answer rules out precisely the pairs
of connected factors. The complexity of unrestricted reducibility is
posed as open in \cite[Sec.~7]{pr} and \cite[pp.~185--186]{rolland}.
A uniform polynomial bound for constructing one
connected pair would require a further argument for choosing a
continuing local split or for finding all candidate splits efficiently.
For example, a local procedure with polynomial-bit setup and testing,
a single trial at \(m=1\), and at most \(m^c\) trials otherwise for
one absolute constant \(c\), would give a polynomial bound even for
the full search: \(\prod_j\beta_j^c\le N^{2c}\). This is a sufficient
condition. The number of local splits alone gives no lower bound for
finding one complete pair.

The representation matters even for a single cycle \(C_n\), \(n\ge2\).
If \(C_n=XY\), both factor maps are surjective and both factors are
connected, hence both are cycles. The product \(C_aC_b\) consists of
\(\gcd(a,b)\) cycles of length \(\operatorname{lcm}(a,b)\).
Thus a nontrivial split exists exactly when \(n\) has at least two
distinct prime divisors \cite[author version, Appendix~A, p.~19]{bcpr}. For \(n\) given in
binary this decision takes polynomial time in \(\log n\): test whether
\(n=p^k\) using exact integer roots for \(1\le k\le\lfloor\log_2 n\rfloor\)
and deterministic primality testing \cite{aks}. Constructing the two
\emph{lengths} already recovers \(p,q\) when \(n=pq\) for distinct primes.
Gaze-Maillot and Porreca establish a related search reduction for
binary-encoded profiles, which record only the state counts at each
distance from a cycle \cite[author version, Theorem~20, p.~8 and encoding on p.~10]{gmp}.

\paragraph{Common anchors and short branches.}
We tested the product identity used in Lemma~\ref{dictionary} and in the
fixed-anchor argument of Section~\ref{multiplicities} on all 9,633 ordered
pairs of equal positive height with at most eight vertices per rooted
tree. There were 108,748 nonempty groups of active siblings at a given
radius, including groups with one child. At every group the common anchor
cut had the required height, all the paired cuts occurred in the observed
product, and different sibling types had different products with this
anchor. At radius two, 136 groups contained distinct types. For a concrete
example, take a root whose two child trees are a two-edge path and the same
path with an additional leaf attached to its root. The three-edge path is
an anchor. The ordinary radius-two cut distinguishes the siblings by that
leaf, which belongs to a branch ending before the cut radius.

\paragraph{Guide budgets and complete pairs.}
For all 3,413 labelled functions on one through five states, direct
calculation checked the budgets of Lemma~\ref{budget} on 45,233 ordered
endpoint pairs with a common \(H\)-step image, giving 139,777 level
budgets. Separately, direct product generation gave a catalogue of all
203 targets on at most 12 states admitting two nontrivial connected
factors. The global search with exhaustive local splitting recovered
all 428 ordered pairs. At its 17,343 local calls of mass at least two
(206 distinct target-and-anchor triples), the weighted splitter of
Section~\ref{weighted} agreed with the exhaustive local splitter.
At each extension the global search checks the cyclic predecessor marks
and the size and degree bounds. It verifies complete pairs by multiplying
their successor tables. The catalogue search enumerates its local splits
exhaustively and compares them with the weighted splitter. The
bit-complexity estimate in Proposition~\ref{count} uses the weighted
enumeration of Proposition~\ref{local}.

\paragraph{Local splitting and specialized multiplicities.}
An independent oracle directly multiplies rooted trees and enumerates
admissible ordered forest pairs. Across 407 calls (347 distinct triples),
it agreed with the weighted splitter on every set of ordered splits.
Of these calls, 153 had no split. The examples include unequal branch
lengths at heights two through five and a projected space of rank three.

On 106 further anchored star-forest instances of mass at most ten
(103 distinct targets), fixing \(\tau=1\) and using the actual
specialized multiplicities again recovered every split found by direct
enumeration. Seven instances had maximum multiplicity two at \(\tau=1\)
and edge bound \(\mu=1\). The bounded search chose \(\tau=2\) in all
seven. In six instances two coprime factors acquired a common root.
In the other instance the factor \(1+2x^2+x^2y\) specialized to
\((1+t^2)^2\) under \((x,y)=(t,t^2)\), coprime to the other
specialized factor \(1+t^3\). The four ordered forest splits in this
example were recovered at both \(\tau=1\) and \(\tau=2\).
The residue formula in Proposition~\ref{linear} counts both sources
of multiplicity.

\paragraph{A trial rejected after exact division.}
On a 420-state target we followed one node with anchors \(S_1,S_2\),
where \(S_d\) is the rooted star with \(d\) children. Its local mass
was \(16\) and its level budget was \(595\). At projected rank four
and \(\tau=2\), the pivot tuple \((1,0,0,0)\) decoded to
\(C=S_1+S_2\) at one shift and content. Exact forest division returned
\[
     D=S_1+S_3+S_4+S_6+S_{12}+S_{18}+S_{24}+S_{72}.
\]
Independent remultiplication gave \(CD=E\). The missing right anchor
\(S_2\) rejected this trial. Another trial at the same node extended
to factors of 21 and 20 states. The supplemental scripts also checked
selected nodes on targets of 60, 360, 2,880 and 34,560 states, finding
respectively 2, 4, 8 and 16 distinct candidate left forests with exact
positive quotients missing the right anchor. These are targeted tests
of the trials counted in \(A_j\) in Proposition~\ref{count}.

\paragraph{Reproducibility.}
The \href{https://github.com/nuuttikuosa/mathematics-research-artifacts}{companion repository}
contains input generators, independent enumerators and expected outputs.
From its \texttt{finite-dynamics-factorisation} directory, run
\texttt{python -B reproduce.py} to repeat the checks. The experiments compare outputs
on finite inputs. The bit-complexity bound in Theorem~\ref{main} uses
deterministic polynomial-bit factorization over \(\QQ\).

\end{document}